\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo}
\usepackage[scaled=0.91]{helvet}
\usepackage{courier}
\usepackage{microtype}
\usepackage{ragged2e}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=24pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage{booktabs,array,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172E40}
\definecolor{sea}{HTML}{006D66}
\definecolor{rust}{HTML}{B33E20}
\definecolor{slate}{HTML}{415B6C}
\definecolor{grid}{HTML}{B9CAD1}
\definecolor{mist}{HTML}{E4F3F0}
\definecolor{clay}{HTML}{FBE8E0}
\definecolor{blue}{HTML}{416B9F}
\definecolor{gold}{HTML}{DFA329}
\definecolor{ivory}{HTML}{F2F5F6}
\hypersetup{pdftitle={A Geometry of Finite Logic},
  pdfsubject={Truth tables, hyperbolic area and the Eisenstein lattice},
  pdfauthor={Mingli Yuan},pdfkeywords={finite logic, interpolation, arithmetic expression geometry, minimum distance diagrams, Eisenstein integers},
  colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true}
\title{A Geometry of Finite Logic}
\author{Mingli Yuan}
\date{12 December 2026}
\renewcommand{\headrule}{\hbox to\headwidth{\color{grid}\leaders\hrule height .45pt\hfill}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2ex plus -.4ex minus -.2ex}{.8ex}{\normalfont\sffamily\bfseries\color{ink}\fontsize{17}{20}\selectfont}}
\renewcommand\@seccntformat[1]{\textcolor{sea}{\csname the#1\endcsname}\hspace{.7em}}
\makeatother
\newcommand{\head}[1]{\par\vspace{4pt}{\sffamily\bfseries\color{sea}#1}\par\nobreak}
\newcommand{\tagline}[1]{\textsf{\bfseries\color{sea}#1}\enspace}
\newcommand{\figcap}[2]{\par\nobreak\begingroup\small\sffamily\color{slate}\raggedright
  \textbf{\color{ink}Figure #1.}\enspace#2\par\endgroup}
\newcommand{\intro}[1]{\begingroup\large\RaggedRight\color{slate}#1\par\endgroup}
\newcommand{\bad}[1]{\textcolor{rust}{#1}}
\newcommand{\tr}{\mathsf{T}}
\newcommand{\fa}{\mathsf{F}}
\newcommand{\fr}{\mathsf{U}}
\newcommand{\Om}{\Omega}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\ee}{\varepsilon}
\newcommand{\cross}{\mathbin{\triangle}}
\newcommand{\linkdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheoremstyle{plainpaper}{7pt}{4pt}{\normalfont}{}{\sffamily\bfseries\color{sea}}{.}{.5em}{}
\theoremstyle{plainpaper}
\newtheorem{prop}{Proposition}
\newtheorem{thm}[prop]{Theorem}
\newtheorem{cor}[prop]{Corollary}

\tikzset{lab/.style={font=\small\sffamily,text=ink},sub/.style={font=\footnotesize\sffamily,text=slate},
  axis/.style={draw=slate,line width=.55pt,-{Stealth[length=4pt]}},
  up/.style={draw=sea,line width=1.5pt,-{Stealth[length=6pt]}},
  down/.style={draw=rust,line width=1.5pt,-{Stealth[length=6pt]}},
  dot/.style={circle,fill=sea,inner sep=1.8pt},
  ball/.style={circle,draw=sea,fill=white,inner sep=1pt,minimum size=17pt,line width=.9pt,font=\small},
  line/.style={draw=grid,line width=.7pt}}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{plain}
\pdfbookmark[1]{A Geometry of Finite Logic}{start}
\begin{center}
{\fontsize{25}{30}\selectfont\bfseries\color{ink}A Geometry of Finite Logic\par}
\vspace{2pt}
{\sffamily\large\color{sea}Truth tables, hyperbolic area and the Eisenstein lattice\par}
\vspace{8pt}
{\large Mingli Yuan\par}
{\small 12 December 2026\par}
\end{center}

\begin{abstract}
Can a diagram tell us which world refutes an inference? We follow a
five-row truth table from the Boolean cube to the upper half-plane and
a periodic grid. Two ways of building the same interpolant enclose a
hyperbolic area measuring the effect of order on logarithmic growth.
Sorting the two columns of an implication gives an L-shaped minimum
distance diagram. We mark the cells that pair a world with itself and
prove that a marked walk admits a shortcut exactly when its world
refutes the inference. The period lattice has sixfold symmetry precisely
when the columns have equal truth counts. In that case the Eisenstein
norm counts satisfying ordered pairs, and the residues label a Goldberg
subdivision. We close by asking which truths can be learned together.
\end{abstract}

\head{One table, three questions}
A world is a row in a table. A proposition is a column of zeros and ones.
We work throughout with an experiment in which precisely five of the eight
binary triples are possible. They have equal probability. Each column can
be read as a yes-or-no question about the unknown row.

\begin{minipage}[c]{.40\linewidth}
\centering
\begin{tabular}{@{}c@{\qquad}ccc@{}}
\toprule
World & $P$& $Q$& $R$\\ \midrule
$a$&0&0&0\\
$b$&0&1&0\\
$\bad{c}$&$\bad{1}$&$\bad{0}$&0\\
$d$&0&0&1\\
$e$&1&1&1\\ \bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.56\linewidth}
All three columns are true twice. Can we still tell that $P$ fails to imply
$Q$? Can two expressions with the same truth table trace different paths?
If we may inspect two entries of the unknown row, which answers can we
obtain together?
\end{minipage}

World $c$ refutes the inference. Follow $c$ as the pictures change. A point can stand for a proposition, a pair of counts or a residue.
Which labels must we keep to find $c$ again?

Our starting point is arithmetic expression geometry \cite{yuan},
where operations move points carrying a numerical value. Here the value
is a truth fraction. To use it well, we will sometimes have to remember
how it was obtained.

\smallskip
{\small\sffamily
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Where to look} & \textbf{What a point records} & \textbf{What to read}\\
\midrule
Boolean cube, \S\S1--2 & A set of worlds & Entailment and interpolation\\
Upper half-plane, \S\S3--5 & Truth mass and total mass & Order, area and divisibility\\
Periodic grid, \S\S6--9 & A residue of a pair of indices & Shortcuts and repetitions\\
Observation complex, \S10 & An obtainable answer & Joint observation\\
\bottomrule
\end{tabular*}}
\newpage

\section{What the distances remember}\label{sec:cube}
\intro{Erase every label on a Boolean cube except the label for falsehood.
How much logic can we reconstruct?}

Let $\Om$ be finite. Identify propositions that agree at every world and
allow every subset of $\Om$. Give each world $w$ a strictly positive weight
$\mu_w$, with $\sum_w\mu_w=1$, and put $\mu(A)=\sum_{w\in A}\mu_w$.
The distance is the probability of disagreement. With $\cross$ denoting symmetric difference,
\[
 d(A,B)=\mu(A\cross B),\qquad H(A)=d(\bot,A)=\mu(A),\qquad \bot=\varnothing.
\]
This is a weighted Hamming cube. Entailment throughout the paper is
relative to the stated set of worlds. Thus $A\models_\Om B$ means $A\subseteq B$.

\begin{prop}[Counterexamples from three distances]\label{prop:excess}
The directed error of an inference is
\begin{equation}
 \ee(A,B):=\tfrac12\bigl(H(A)+d(A,B)-H(B)\bigr)=\mu(A\setminus B).
 \label{eq:error}
\end{equation}
Consequently $A\models_\Om B$ exactly when $A$ lies in the metric interval
$[\bot,B]=\{C:d(\bot,C)+d(C,B)=d(\bot,B)\}$.
\end{prop}
\begin{proof}
Follow a single coordinate along $\bot,A,B$. The sequence $0,1,0$ pays
twice for that coordinate and ends where it started. Every other sequence
pays exactly its endpoint distance. Sum over the coordinates. Since each
weight is positive, zero error rules out every counterexample.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.66cm]
\foreach \x/\z in {0/a,1/b,2/c,3/d,4/e} \node[lab] at (\x+.5,.64){$\z$};
\foreach \y/\z in {0/\bot,1/P,2/Q}{
 \node[left] at (-.15,-\y){$\z$};
 \foreach \x in {0,1,2,3,4} \filldraw[fill=ivory,draw=white] (\x,-\y-.42) rectangle ++(1,.84);}
\foreach \x/\y in {4/1,1/2,4/2} \fill[sea] (\x+.02,-\y-.38) rectangle ++(.96,.76);
\fill[rust] (2.02,-1.38) rectangle ++(.96,.76);
\draw[rust,line width=.95pt,rounded corners=2pt] (2.04,.49) rectangle (2.96,-2.47);
\begin{scope}[xshift=7.1cm,x=1cm,y=1cm]
\draw[sea,line width=1.15pt] (0,-1.52)--(2,0)node[midway,above left]{$2/5$}--(4,-1.52)node[midway,above right]{$2/5$};
\draw[slate,dashed] (0,-1.52)--(4,-1.52)node[midway,below]{$2/5$};
\node[dot,label=left:$\bot$] at (0,-1.52){};
\node[dot,label=above:$P$] at (2,0){};
\node[dot,label=right:$Q$] at (4,-1.52){};
\end{scope}
\end{tikzpicture}
\end{center}
\figcap{1}{The detour through $P$. A filled square means true. The three distances
give an error of $1/5$. To name the offending world $c$ we also need the coordinate labels.
The triangle at right is a schematic of the distances.}

\head{Recovering the connectives}
For any two vertices $A,B$, the interval $[A,B]$ consists of the columns
that agree with them wherever they agree with one another. Hence the three
pairwise intervals of $A,B,C$ have one common vertex $m(A,B,C)$, their
coordinatewise majority. This is the familiar median operation
\cite{median}. The unique farthest vertex from $A$ is its complement. We obtain
\[
 \top=\neg\bot,\qquad A\land B=m(\bot,A,B),\qquad
 A\lor B=m(\top,A,B),\qquad A\to B=\neg A\lor B.
\]
Why keep the label $\bot$? For any $D$, the map $A\mapsto A\cross D$
preserves all distances and sends $\bot$ to $D$. The choice of falsehood
orients the order recovered from the metric.

There is a limit to this reconstruction. If a chain of entailments returns
to its starting point, all its vertices coincide. Where then should we look
for a loop? We will first draw the steps of a construction, and later ask
which answers one experiment can deliver together.
\newpage

\section{Which intermediate statements are possible?}\label{sec:int}
\intro{One person has established a premise. Another needs a conclusion.
They can exchange only statements in a shared vocabulary.}

\head{Forgetting a variable}
Let $p:X\times Y\to X$ forget the second coordinate and write
$p^*C=C\times Y$. For a relation $V\subseteq X\times Y$, the existential
quantifier keeps each $x$ whose fibre meets $V$. The universal quantifier
keeps each $x$ whose fibre is contained in $V$. Equivalently,
\[
  \exists_Y V\subseteq C\ \Longleftrightarrow\ V\subseteq p^*C,
  \qquad C\subseteq\forall_Y V\ \Longleftrightarrow\ p^*C\subseteq V .
\]
These are the usual adjunctions \cite{lawvere}. With the map $p^*$ specified,
the order recovered in \S\ref{sec:cube} determines both quantifiers. A single
occupied cell already puts a whole fibre into $p^*(\exists_Y V)$, even if
erasing that cell would change fewer entries. For example, a fibre with
entries $(0,0,1)$ becomes $(1,1,1)$ in the smallest containing cylinder
and $(0,0,0)$ in the largest cylinder contained in the relation.

\head{A finite form of interpolation}
Let $s\in\Om$ be shared data and let $l,r$ be private data. Suppose that
$A(l,s)$ implies $B(s,r)$ for every admissible triple. Assume that at each
$s$ all combinations of the two private inputs are allowed. Set
\begin{equation}
 \tr=\{s:\exists l\,A(l,s)\},\quad
 \fa=\{s:\exists r\,\neg B(s,r)\},\quad
 \fr=\Om\setminus(\tr\cup\fa).
 \label{eq:blocks}
\end{equation}
A shared state in both $\tr$ and $\fa$ would let us combine the two
witnesses into a counterexample. Thus $\tr\cap\fa=\varnothing$.

An interpolant $I(s)$ satisfies $A\models I\models B$. The first inclusion
forces a yes on $\tr$, the second a no on $\fa$. Every remaining choice
works. With every subset of $\Om$ expressible, the full answer is the interval
\begin{equation}
  \mathcal I=[\tr,\Om\setminus\fa]
    =\{\tr\cup X:X\subseteq\fr\},\qquad
  \operatorname{diam}\mathcal I=\mu(\fr).
  \label{eq:inter}
\end{equation}
Indeed, the endpoints differ on all of $\fr$ and any two answers differ
only there. This elementary instance of Craig interpolation uses the
strongest and weakest interpolants \cite{craig,eks}.

\begin{minipage}[c]{.39\linewidth}
\centering
\begin{tikzpicture}[x=.95cm,y=.89cm]
\coordinate (t) at (0,0);\coordinate (p) at (2,0);\coordinate (q) at (0,1.95);
\coordinate (r) at (1,1);\coordinate (pq) at (2,1.95);
\coordinate (pr) at (3,1);\coordinate (qr) at (1,2.95);\coordinate (b) at (3,2.95);
\draw[slate,thick] (t)--(p)--(pq)--(q)--cycle (r)--(pr)--(b)--(qr)--cycle
  (t)--(r) (p)--(pr) (q)--(qr) (pq)--(b);
\foreach \v in {pq,pr,qr}\node[draw=slate,fill=white,circle,inner sep=2pt] at (\v){};
\foreach \v/\txt in {t/\tr,p/P,q/Q,r/R,b/B} \node[ball,fill=mist] at (\v){$\txt$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}
\tagline{The five worlds.} Take $A=P\land Q\land R$ and
$B=P\lor Q\lor R$ on our original rows.
Then $\tr=\{e\}$, $\fa=\{a\}$ and $\fr=\{b,c,d\}$. There are eight
interpolants, one for each choice of three free bits.
\figcap{2}{An edge changes one of $b,c,d$. The unlabelled vertices add
two free worlds to $\tr$. The top vertex adds all three.}
\end{minipage}

The example uses no private variables. Each displayed coordinate $P,Q,R$
is an interpolant, and every subset of our five distinct rows can be
defined by a Boolean formula in those coordinates.

Exactly one of the three free worlds belongs to $P$. We next build that
answer twice, changing only the order in which we restore the forced worlds.
\newpage

\section{Two ways to build the same answer}\label{sec:transport}
\intro{Try the two expressions below. Cover the outermost operation of each.
What remains in view?}
\[
 I_1=\neg\fa\land(\tr\lor X),\qquad
 I_2=\tr\lor(\neg\fa\land X).
\]
Since $\tr\cap\fa=\varnothing$, these agree for every $X$. For the two
constructions start with the restriction of $X$ to $\fr$. The first route
restores the forced yeses and then the forced noes. The second restores
the same blocks in reverse order. Intermediate fractions refer only to
the part of the domain already restored.

\head{Conditional fractions and affine maps}
Allow positive masses with any total. Write $u,t,f$ for the masses of
$\fr,\tr,\fa$ and suppose $u>0$. Let $v_0=\mu(X\cap\fr)/u$. When the
current mass is $m$ and its true fraction is $v$, restoring a block of mass
$s$ gives, with $q=m/(m+s)$,
\[
 O_q(v)=1-q+qv\quad\text{(true block)},\qquad
 A_q(v)=qv\quad\text{(false block)} .
\]
The value of $q$ changes at each step. Both routes give
$(uv_0+t)/(u+t+f)$. Knowing only the global mass of $X$ would be
insufficient. For instance $X=\{e\}$ and $X=\{c\}$ have the same mass
but give different interpolants.

\head{A lift to the upper half-plane}
In the basic model of arithmetic expression geometry (AEG), the assignment
is $v=-x/y$ with $y>0$ \cite[Eq.~(10)]{yuan}. Take $y=m$ and $x=-mv$.
The affine map $v\mapsto b+qv$, $q>0$, lifts to
\begin{equation}
  (x,y)\longmapsto\bigl(x-by/q,\ y/q\bigr).
  \label{eq:lift}
\end{equation}
Substitution recovers the affine map. After inserting true mass $p$ and
false mass $r$ we have $x=-uv_0-p$ and $y=u+p+r$. In the centred coordinate
$\xi=x+y/2$, a true unit adds $(-1/2,1)$, a false unit adds $(1/2,1)$
and negation sends $\xi$ to $-\xi$.

\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}[x=2.19cm,y=2.19cm,lab]
\foreach \y/\m in {0/3,1/4,2/5}{
  \draw[grid,dashed] (-.61,\y)--(1.5,\y);
  \node[sub,left] at (-.61,\y){$\m$};}
\node[sub] at (-.75,2.33){$y$};
\draw[grid] (.5,-.12)--(.5,2.15);
\fill[mist] (.5,0)--(0,1)--(.5,2)--(1,1)--cycle;
\draw[up] (.5,0)--(0,1);
\draw[down] (0,1)--(.5,2);
\draw[down] (.5,0)--(1,1);
\draw[up] (1,1)--(.5,2);
\node[below] at (.5,0){$1/3$};
\node[above] at (.5,2){$2/5$};
\node[left,fill=white,inner sep=1.5pt] at (-.02,1){$2/4$};
\node[right,fill=white,inner sep=1.5pt] at (1.02,1){$1/4$};
\node[sub,font=\scriptsize] at (.5,1){$\log(16/15)$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\tagline{Building $P$.} Count each world once.
On $\{b,c,d\}$ only $c$ is true. Adding $e$ first gives $2/4$.
Adding $a$ first gives $1/4$. Both routes end at $2/5$.

\figcap{3}{The axes are $\xi$ and $y$. Labels at the corners give
the fractions $v$. A true insertion goes left and up, a false insertion
right and up. The number inside is computed in \S\ref{sec:area}.}
\end{minipage}

The two paths in Figure 3 record a construction. They give the same
point $P$ in Figure 2. Counting every world once instead of giving it
mass $1/5$ scales both coordinates by five and preserves hyperbolic area.
\newpage

\section{What does the enclosed area measure?}\label{sec:area}
\intro{Each route expands the domain from three worlds to five.
Which operation receives the larger share of this growth?}

Credit each insertion with $\log(m_{\rm after}/m_{\rm before})=-\log q$.
The credits add to $\log((u+t+f)/u)$. A true insertion of one world in
Figure 3 receives $\log(4/3)$ when it comes first and $\log(5/4)$ when
it comes second. Its gain from going first is $\log(16/15)$.

\begin{prop}[The order of two insertions]\label{prop:area}
Equip the centred half-plane with the curvature $-1$ metric
$g=(\dd\xi^2+\dd y^2)/y^2$. The region between the two paths obtained
by restoring blocks of masses $t$ and $f$ with straight segments has area
\begin{equation}
 \mathcal A=\log\frac{(u+t)(u+f)}{u(u+t+f)} .
 \label{eq:area}
\end{equation}
This is exactly the gain in the true block's logarithmic credit when it
is inserted first. The gain is independent of the starting fraction.
\end{prop}
\begin{proof}
In the rectangle $0\le p\le t$, $0\le r\le f$, write $m=u+p+r$. The
separate and total credits are the integrals of
\[
 \omega_T=\frac{\dd p}{m},\qquad
 \omega_F=\frac{\dd r}{m},\qquad
 \omega_T+\omega_F=\dd\log m .
\]
The true-first path followed by the reverse of the false-first path is
the positively oriented boundary. Since $\dd\omega_T=\dd p\wedge\dd r/m^2$,
Stokes' theorem gives the credit difference. The map to $(\xi,y)$ has
$\xi=u(1/2-v_0)+(r-p)/2$ and $y=m$. Its Jacobian is $-1$. The unsigned
area therefore equals
\[
 \int_0^t\!\int_0^f\frac{\dd r\,\dd p}{(u+p+r)^2}
 =\log\frac{u+t}{u}-\log\frac{u+t+f}{u+f}.
 \qedhere
\]
\end{proof}

\head{How to read the curves}
Extending the assignment to the full half-plane gives $v=1/2-\xi/y$. Its levels are rays from the boundary
origin. Its hyperbolic gradient has components $(-y,\xi)$, so its integral
curves lie on semicircles $\xi^2+y^2=\mathrm{constant}$.
Equation~\eqref{eq:lift} takes a level ray to another level ray. For instance $O_{1/2}$ sends the unit gradient semicircle to
\[
  (\xi'+y'/4)^2+(y'/2)^2=1,\qquad y'>0 .
\]
Thus the image of a gradient curve can quite visibly differ from a
gradient curve through the image point.

The metric here is a choice. The credit calculation determines an area
form, which alone does not determine lengths. In \S\ref{sec:rows} we
change the vertical scale for a different purpose.

\head{A check when the paths fail to close}
Allow $\tr$ and $\fa$ to overlap, keeping $\fr$ nonempty. The original
expressions $I_1,I_2$ differ exactly on $\tr\cap\fa$. At their common final
height the horizontal gap is its mass. After division by the total mass
this is the disagreement distance of \S\ref{sec:cube}. The disjoint-block
area formula requires the original disjointness hypothesis.
\newpage

\section{The integer rows of the half-plane}\label{sec:rows}
\intro{When can exactly one world in three be true? The level ray already
contains the answer, once we specify which points count as integers.}

Give each world unit mass. For a column with $h$ false entries and $k$ true
ones set $n=h+k$. The point in the original $(x,y)$ coordinates is $(-k,n)$.
A ray of reduced fraction $a/b$ meets row $n$ at a count point exactly
when $b\mid n$, since the horizontal index must be $na/b$. In particular,
the ray $1/3$ visits rows $3,6,9,\ldots$.

\head{Divisibility from first appearances}
A direction $k/n$, with $0<k<n$, first occurs in row $n/\gcd(n,k)$.
Thus $\varphi(n)$ interior directions first appear on row $n$. For
$n\ge2$ every interior direction is new exactly when $n$ is prime. This
is the elementary reduced-fraction criterion, drawn in a different way.

\begin{center}
\begin{tikzpicture}[x=.87cm,y=.87cm]
\begin{scope}[xshift=0pt]
\foreach \s in {1,...,6}{
  \draw[grid,thin] ({-.5*\s},{.8660254*\s})--({.5*\s},{.8660254*\s});
  \foreach \j in {1,...,\s}{
    \draw[grid,thin] ({.5*\s-\j},{.8660254*\s})--({.5*(\s-1)-\j+1},{.8660254*(\s-1)})--({.5*\s-\j+1},{.8660254*\s});}}
\draw[sea,thick,densely dashed] (0,0)--(1.16,6.028);
\draw[rust,line width=1.1pt] (60:4.358899) arc (60:120:4.358899);
\foreach \s in {1,...,6}{
  \foreach \j in {0,...,\s}{
   \fill[slate] ({.5*\s-\j},{.8660254*\s}) circle (1.25pt);}
  \node[sub,right] at ({.5*\s+.15},{.8660254*\s}){$\s$};}
\node[sub] at (3.48,5.68){$n$};
\foreach \s/\j in {3/1,6/2}
  \filldraw[fill=sea,draw=white] ({.5*\s-\j},{.8660254*\s}) circle (3.15pt);
\foreach \x in {-.5,.5}\filldraw[fill=rust,draw=white] (\x,4.330127) circle (3.2pt);
\fill[white,draw=slate] (0,0) circle (1.6pt);
\node[sub,below] at (0,0){$0$};
\node[lab,text=sea,above] at (1.16,6.026){$1/3$};
\node[sub,above] at (-2.55,5.31){all true};
\node[sub,above] at (2.53,5.31){all false};
\end{scope}
\begin{scope}[xshift=4.55cm,yshift=4.42cm]
\node[anchor=north west,inner sep=0pt,text width=7.3cm] at (0,0){%
\textsf{\color{sea}\bfseries A second scale}\\[3pt]
To draw equilateral triangles keep $\xi$ and
scale the height by $\sqrt3/2$. With
$\eta=e^{\pi i/3}$ and $\Lambda=\Z[\eta]$, the new complex coordinate is
\[
 Z=x+\eta y=\eta(h+k\eta).
\]
A false entry adds $\eta$ and a true one adds
$\eta^2$. Replacing a false entry by a true one
moves left by one. Negation is $Z\mapsto-\overline Z$.};
\end{scope}
\end{tikzpicture}
\end{center}
\figcap{4}{The dashed ray records a repeated fraction. The other two marked points
on row five lie on $|Z|^2=19$, at fractions $2/5$ and $3/5$. The origin
records the empty word and lies outside the open half-plane.}

The Eisenstein integers are the points $a+b\eta$ with $a,b\in\Z$.
The identity $\eta^2=\eta-1$ makes them a ring. Multiplying by $\eta$
rotates the plane by $60^\circ$. The nonnegative counts occupy just one
sector of this lattice. Set $\alpha=h+k\eta$. Two readings of the same
point are
\begin{equation}
 -\frac{\operatorname{Re}Z}{\operatorname{Im}Z}=\frac{2k/n-1}{\sqrt3},
 \qquad N(\alpha)=|Z|^2=h^2+hk+k^2.
 \label{eq:norm}
\end{equation}
The first reading recovers the fraction. The second will count
satisfying ordered pairs. This rescaling preserves rays and
incidences. It changes the metric. The semicircle in Figure 4 is a
gradient curve in the new standard half-plane metric, and need not be the
image of a gradient curve from \S\ref{sec:area}.

The two readings are identical for $P,Q,R$. Neither tells us where
$P$ and $Q$ disagree. We now put the world labels back.
\newpage

\section{A counterexample becomes a shortcut}\label{sec:shortcut}
\intro{The statement $P(c)\to Q(c)$ is false. We will find that same
failure by replacing a six-step walk with a single step.}

Take two nonconstant columns $A,B$ on $n$ equally weighted worlds.
On two copies of the world set choose ranks $i,j$ from $0$ to $n-1$.
Put the false entries of $A$ first on the horizontal axis, and the true
entries of $B$ first on the vertical axis. Break ties in any order but
keep the row names. Write
\[
 h=|\Om\setminus A|,\qquad k=|B|.
\]
The square now tests $A(u)\to B(w)$ for all ordered pairs $(u,w)$.
The cells where this material implication holds form the L-shaped set
\begin{equation}
 D=\{(i,j)\in\{0,\ldots,n-1\}^2:i<h\ \text{or}\ j<k\}.
 \label{eq:L}
\end{equation}
Entailment asks about just the $n$ marked cells $(i(w),j(w))$.
They are the original diagonal carried along by the two sorts.

\begin{center}
\begin{tikzpicture}[x=.88cm,y=.88cm,lab]
\foreach \i in {0,...,4}{
 \foreach \j in {0,...,4}{
  \pgfmathtruncatemacro{\rnum}{mod(\i+8*\j,19)}
  \ifnum\i>2
    \ifnum\j>1
       \filldraw[fill=clay,draw=white] (\i,\j) rectangle ++(1,1);
       \node[rust] at (\i+.5,\j+.5){$\times$};
    \else
       \filldraw[fill=mist,draw=white] (\i,\j) rectangle ++(1,1);
       \node[sea] at (\i+.5,\j+.5){\rnum};
    \fi
  \else
    \filldraw[fill=mist,draw=white] (\i,\j) rectangle ++(1,1);
    \node[sea] at (\i+.5,\j+.5){\rnum};
  \fi
 }}
\foreach \x/\z in {0/a,1/b,2/d,3/c,4/e} \node[below] at (\x+.5,-.04){$\z$};
\foreach \y/\z in {0/b,1/e,2/a,3/c,4/d} \node[left] at (-.04,\y+.5){$\z$};
\foreach \x/\y in {0/2,1/0,2/4,4/1} \draw[ink,line width=.9pt] (\x+.5,\y+.5) circle (.405);
\draw[rust,line width=1.4pt] (3.5,3.5) circle (.406);
\draw[sea,line width=.8pt] (0,0)--(5,0)--(5,2)--(3,2)--(3,5)--(0,5)--cycle;
\node[sub] at (2.5,-1.03){$P$ false first $\longrightarrow$};
\node[sub,rotate=90] at (-1.06,2.5){$Q$ true first $\longrightarrow$};
\begin{scope}[xshift=7.1cm]
\foreach \x in {0,...,4} \draw[line] (\x,0)--(\x,4);
\foreach \y in {0,...,4} \draw[line] (0,\y)--(4,\y);
\foreach \i in {0,...,4}\foreach \j in {0,...,4}{\fill[slate] (\i,\j) circle (1pt);}
\draw[down] (0,0)--(3,0)--(3,3);
\draw[up] (0,0)--(0,1);
\fill[ink] (0,0) circle (2pt);
\node[below left] at (0,0){$0$};
\node[above right,fill=white,inner sep=1pt,text=rust] at (3,3){$(3,3)$};
\node[left,text=sea] at (-.02,1){$(0,1)$};
\draw[densely dashed,slate,line width=.8pt] (0,1)--node[fill=white,inner sep=1.7pt,sloped,above,font=\footnotesize]{period $(3,2)$}(3,3);
\node[sub] at (2,-1.03){Both walks end at residue $8$};
\end{scope}
\end{tikzpicture}
\end{center}
\figcap{5}{Left, the five circles carry the same world on both axes. Only
$c$ lies in the excluded corner. The numbers are residues modulo $19$.
Right, steps go east or north. We identify endpoints that differ by a period.}

\head{Read the example without any lattice theory}
For $A=P$ and $B=Q$, we have $(h,k)=(3,2)$. Start at $0$ on a clock
with $19$ positions. An east step adds $1$, a north step adds $8$.
Cell $(i,j)$ lands at $i+8j$ modulo $19$. The five marked cells, in order
$a$ through $e$, are
\[
 (0,2),\quad(1,0),\quad\bad{(3,3)},\quad(2,4),\quad(4,1).
\]
The marked cell for $c$ is
$(3,3)$. Its $3+3=6$ steps land at $27\equiv8$, which can also be
reached by one north step.

Every excluded cell has this shortcut. Subtracting $(3,2)$ saves five steps
and changes the clock reading by $3+2\cdot8=19$. Why are the other cells safe? The next page proves that the
other $19$ cells already give shortest walks. Section~\ref{sec:walk} explains
where the clock came from.

The distinction between the table and its marks matters. Replacing $Q$
by $P$ leaves the L shape unchanged. All five marks now lie inside it.
The number of satisfying ordered pairs stays at $19$, while the number
of counterexamples to entailment drops from one to zero.
\newpage

\section{The translation in both directions}\label{sec:theorem}
\intro{We first construct a periodic grid for any two nonconstant columns.
A rotation test then tells us exactly when Eisenstein integers enter.}

Use the ranks of \S\ref{sec:shortcut}. Identify integer pairs that differ
by any integral combination of
\[
 u=(n,-(n-k)),\qquad v=(-(n-h),n),\qquad u+v=(h,k).
\]
Write $L=\Z u+\Z v$ and $G=\Z^2/L$. Each point of $G$ is one
class of mutually identified endpoints. Take only east and north steps. Let $\ell(i,j)$ be the least number of steps from zero to
the class of $(i,j)$. The underlying L-shaped minimum distance diagrams
are classical \cite{oldL,aguilo,gomez}. We use their reduction rule to test entailment.

\begin{thm}[Matched worlds and shortest paths]\label{thm:matched}
Each class of $G$ has exactly one representative in $D$. For
$0\le i,j<n$, the excess length is
\begin{equation}
  i+j-\ell(i,j)=(h+k)\min\{\lfloor i/h\rfloor,\lfloor j/k\rfloor\}.
  \label{eq:short}
\end{equation}
In particular, $A\models_\Om B$ if and only if every marked cell gives a
shortest walk. The error $\ee(A,B)$ is the fraction of marked cells with
positive excess.
\end{thm}
\begin{proof}
The index is $M=\det(u,v)=n^2-(n-h)(n-k)=|D|$.
Every class has a nonnegative representative since adding $M$ to either
coordinate preserves its class. Starting with nonnegative coordinates,
subtract $u$ if $i\ge n$, $v$ if $j\ge n$, or $(h,k)$ if both $i\ge h$
and $j\ge k$. Each move preserves nonnegativity and lowers the coordinate
sum by $k$, $h$ or $h+k$. The process stops in $D$. Counting gives
uniqueness.

Every directed walk has nonnegative counts, so this unique representative
has the smallest possible sum. Inside the original square only the third
move applies, exactly as many times as the minimum in~\eqref{eq:short}.
It applies at least once on a marked cell precisely if the same world
makes $A$ true and $B$ false. This proves both readings.
\end{proof}

\begin{prop}[The rotation test]\label{prop:rotation}
Embed $(i,j)$ as $i+j\eta$ in $\Lambda$. Then $\eta L=L$ exactly when
$|A|=|B|$. In that case $L=(h+k\eta)\Lambda$.
\end{prop}
\begin{proof}
The rotation is $(i,j)\mapsto(-j,i+j)$. The rotated $u$ minus $u+v$
is $(n-h-k,0)$. If $L$ is invariant, this vector lies in $L$.
Its absolute first coordinate is less than $n$. A nonzero such horizontal
period would give two representatives of zero in $D$. Hence $h+k=n$,
equivalently $|A|=|B|$. Conversely, for $\alpha=h+k\eta$ and $h+k=n$,
we have $u=\bar\eta\alpha$ and $v=\eta\alpha$. As $\bar\eta+\eta=1$,
these generate $\alpha\Lambda$ over $\Z$.
\end{proof}

\head{Return to the first triangle}
When $h+k=n$, at least one of $h,k$ is at least $n/2$. The minimum
in~\eqref{eq:short} is then zero or one. Each counterexample costs
exactly $n$ extra steps. Combining the two pictures gives
\[
 \frac{d(A,B)}{2}=\ee(A,B)
   =\frac{1}{n^2}\sum_{w\in\Om}
    \bigl(i(w)+j(w)-\ell(i(w),j(w))\bigr).
\]
Only $c$ contributes in Figure 5. Its excess $6-1$ gives $5/25=1/5$, as in Figure 1.
\newpage

\section{Truth tables as closed walks}\label{sec:walk}
\intro{Consider one nonconstant column, or two with equal counts. The
periods now come from a single Eisenstein integer.}

Write $n=h+k$, $\alpha=h+k\eta$ and $G_\alpha=\Lambda/\alpha\Lambda$.
There are two ways to compute the size of this group,
\begin{equation}
 N=N(\alpha)=h^2+hk+k^2=n^2-hk
   =\#\{(u,w)\in\Om^2:A(u)\to B(w)\text{ is true}\}.
 \label{eq:count}
\end{equation}
The count allows repeated worlds. It excludes exactly the $k$ true
antecedents paired with the $h$ false consequents. This also explains a choice
of angle. If two unit steps are required to give squared displacement
$N$ after $h$ and $k$ steps, the cosine rule forces
$2hk\cos\theta=hk$, hence $\theta=60^\circ$. The requirement is extra
geometric data.

\head{Recovering the original row order}
Return to the unsorted table. Rotate the steps of Figure 4 by $\bar\eta$.
Read a zero as $+1$ and a one as $+\eta$ in $G_\alpha$. Every word with
$h$ zeros and $k$ ones returns to zero since its displacement is $\alpha$.

\begin{cor}\label{cor:loops}
The shortest nonempty returns have length $n$. From a fixed starting
point their words are precisely the $\binom nk$ truth columns with these counts.
\end{cor}
\begin{proof}
Every count pair of sum less than $n$ belongs to $D$. Only $(0,0)$
represents zero there. At sum $n$ the only mixed pair outside $D$
is $(h,k)$. The two pure pairs $(n,0),(0,n)$ reduce to $(0,h),(k,0)$,
respectively, both nonzero representatives in $D$.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=.8cm]
\foreach \y/\word/\nodes in {1/00101/{0,1,2,10,11,0},0/01001/{0,1,9,10,11,0}}{
  \node[lab,anchor=east] at (-.52,\y){\texttt{\word}};
  \foreach \p [count=\index from 0] in \nodes {
    \node[ball,minimum size=16pt] at (1.58*\index,\y){$\p$};}
 }
\foreach \j/\dy/\colour/\lab in {0/1/sea/1,1/1/sea/1,2/1/rust/8,3/1/sea/1,4/1/rust/8,0/0/sea/1,1/0/rust/8,2/0/sea/1,3/0/sea/1,4/0/rust/8}
  \draw[\colour,line width=.9pt,-{Stealth[length=4pt]}] (1.58*\j+.33,\dy)--node[above,font=\scriptsize,inner sep=1.5pt]{$+\lab$}(1.58*\j+1.25,\dy);
\end{tikzpicture}
\end{center}
\figcap{6}{$P$ and $Q$ make different shortest returns. Here
$\eta\alpha=5\eta-2$ and the quotient has prime order $19$.
Thus $[1]$ generates it and $5\cdot8\equiv2\pmod{19}$ gives $[\eta]=[8]$. At step three, $P$ reads one and $Q$ reads zero. This is world $c$ again.}

\head{An arithmetic test for a new direction}
Replacing a zero by a one changes the sum by $\eta-1$. Iterate this
translation on the fixed quotient, even after the finite row ends.
As $\eta-1=\eta^2$ is a unit, its additive
order equals that of $1$. Since $s/\alpha=s(n-k\eta)/N$, the least positive
integer $s$ in $\alpha\Lambda$ is $N/\gcd(N,n,k)=N/\gcd(n,k)$. The
translation has $\gcd(n,k)$ orbits. Thus a fraction first appears on its
current row exactly when one orbit visits the entire quotient. This reads
ordinary primality via \S\ref{sec:rows}. It does not test whether $\alpha$ is prime.

\head{Two parameters of norm 91}
The counts $(6,5)$ and $(9,1)$ give the same norm $91$. The shortest
returns have lengths $11$ and $10$, with $462$ and $10$ possible words,
respectively. The same radius can therefore give different return lengths.
\newpage

\section{From nineteen cells to a Goldberg polyhedron}\label{sec:gold}
\intro{What becomes of the $19$ satisfying pairs when we fold up the grid?}

Unfold the unit faces of a regular icosahedron on $\Lambda$. Draw the
finer grid $\alpha^{-1}\Lambda$ of mesh $1/|\alpha|$, continuing across
each seam by unfolding the next face. A seam can cut a fine triangle.
Take the dual, placing one polygon around each fine vertex. This is the
Goldberg--Coxeter construction \cite{gc}.

Division by $\alpha$ sends $[i+j\eta]$ to $[(i+j\eta)/\alpha]$, identifying
$G_\alpha$ with $K=\alpha^{-1}\Lambda/\Lambda$. Oriented unfoldings
differ by a coarse lattice translation and a rotation through a multiple
of $60^\circ$. The rotation orbit of a point in $K$ is therefore
independent of the chart.

\begin{center}
\begin{tikzpicture}[lab]
\begin{scope}[x=4.52cm,y=4.52cm]
\coordinate (A) at (0,0);\coordinate (B) at (1,0);\coordinate (C) at (.5,.8660254);
\foreach \r/\a/\b in {4/1/11,5/6/9,6/11/7,8/2/3,9/7/1,12/3/14,16/4/6,17/9/4,18/14/2}{
  \coordinate (v\r) at ({(\a+.5*\b)/19},{.8660254*\b/19});}
\draw[slate,thick] (A)--(B)--(C)--cycle;
\foreach \a/\b in {A/v8,B/v18,C/v12,v4/v12,v4/v5,v4/v16,v5/v12,v5/v6,v5/v16,v5/v17,v6/v17,v6/v18,v8/v16,v8/v9,v9/v16,v9/v17,v16/v17,v17/v18}{
  \draw[line] (\a)--(\b);}
\foreach \z in {A,B,C}\node[circle,fill=rust,text=white,inner sep=1.4pt,minimum size=15pt,font=\sffamily\footnotesize\bfseries] at (\z){0};
\foreach \i/\col/\tx in {4/gold/ink,5/blue/white,6/gold/ink,8/sea/white,9/gold/ink,12/sea/white,16/blue/white,17/blue/white,18/sea/white}
  \node[circle,fill=\col,text=\tx,inner sep=1pt,minimum size=15pt,font=\sffamily\footnotesize\bfseries] at (v\i){\i};
\end{scope}
\begin{scope}[shift={(8.2cm,1.91cm)},x=2.25cm,y=2.25cm]
\input{goldberg-32.tex}
\end{scope}
\foreach \x/\y/\col/\seq in {
0/0/rust/{0},
0/1/sea/{1, 8, 7, 18, 11, 12},
1/0/blue/{2, 16, 14, 17, 3, 5},
1/1/gold/{4, 13, 9, 15, 6, 10}}{
 \fill[\col] (-.5+5.9*\x,-.8-.47*\y) circle (3.8pt);
 \node[sub,anchor=west] at (-.26+5.9*\x,-.8-.47*\y){\seq};}
\end{tikzpicture}
\end{center}
\figcap{7}{One unfolded face and the spherical dual for $(h,k)=(3,2)$.
Colours label the orbits of multiplication by $8$ modulo $19$. A coarse corner has label zero. The labels use the ranks in Figure 5.}

\head{Counting the faces of each colour}
Let a nonzero orbit have size $s$. A unit lattice parallelogram contains $s$
points of that orbit, counting boundary points with half weight. A half-turn
about its centre interchanges its two unit triangles and preserves the orbit.
Each triangle therefore receives $s/2$ points with the same edge convention.
Over twenty faces this gives $10s$ hexagons. The zero class gives the twelve
original vertices, each of degree five, hence twelve pentagons. The three
nonzero orbits above give $60$ hexagons each.

\head{Contraposition is a reflection}
For $\neg B(w)\to\neg A(u)$, exchange the two rank lists. This interchanges
$i,j$ and changes $\alpha$ to $\alpha'=k+h\eta=\eta\bar\alpha$. On the two
fine grids the correspondence is conjugation, since
\[
 \frac{j+i\eta}{\alpha'}=\overline{\left(\frac{i+j\eta}{\alpha}\right)} .
\]
\head{What happens to the arrows?}
On taking rotation orbits, $t=[1/\alpha]$ and $-t$ become indistinguishable.
Adding $t$ gives $2t$ and $0$, which are distinguishable since the order
of $t$ is $N/\gcd(h,k)\ge3$. A directed step therefore needs a local
choice of direction. The colours alone cannot specify the walk.
\newpage

\section{What can be learned together?}\label{sec:end}
\intro{All three columns can serve as interpolants for the same inference.
What changes if an observer must actually obtain the answers?}

A question reveals one of $P,Q,R$ at the unknown world. The next
question may depend on the previous answer. An observer may compute
any function of the answers at no extra cost. This is the deterministic
decision-tree model with a promise on its input \cite{queries}. The
promise is exactly the set of five rows on page one.

Call a collection of interpolants \emph{jointly observable in $k$ questions}
if one tree of depth at most $k$ outputs all their truth values at every
world. Subcollections can use the same tree, so the jointly observable
collections form a simplicial complex $K_k$. Here a vertex is a possible
answer function. An edge means that one procedure can obtain two answers.

\head{Three edges, a missing face and a filling}
Any two of $P,Q,R$ are jointly observable in two questions. All three
together distinguish five rows. A binary tree of depth two has at most
four leaves, so the three do not span a face of $K_2$. Three questions
suffice. What follows about the loop of three edges?

\begin{center}
\begin{tikzpicture}[lab,x=1cm,y=1cm]
\foreach \s/\tit in {0/{Only the three columns},6.2/{Including a fourth answer}}{
\begin{scope}[xshift=\s cm]
\coordinate (p) at (-1.67,0);\coordinate (q) at (1.67,0);\coordinate (r) at (0,2.46);
\coordinate (t) at (0,.83);
\ifdim \s pt>0pt
 \fill[mist] (p)--(q)--(t)--cycle;
 \fill[blue!10] (p)--(t)--(r)--cycle;
 \fill[gold!18] (r)--(t)--(q)--cycle;
 \draw[slate] (p)--(t)--(q) (t)--(r);
 \node[ball,draw=rust] at (t){$\tr$};
\fi
\draw[sea,line width=1.2pt] (p)--(q)--(r)--cycle;
\foreach \v/\txt in {p/P,q/Q,r/R} \node[ball] at (\v){$\txt$};
\node[sub] at (0,-.66){\tit};
\end{scope}}
\end{tikzpicture}
\end{center}
\figcap{8}{The left triangle has no interior face. On the right each of
the three smaller triangles has its own two-question procedure. The drawing
shows a subcomplex of $K_2$.}

On these five rows each pair gives the same conjunction,
\[
 \tr=\{e\}=P\land Q=Q\land R=R\land P .
\]
Asking $P$ and $Q$ also reveals $\tr$, and similarly for the other two
pairs. Thus the three smaller triangles in Figure 8 are present. Their
union fills the loop. No one tree with two questions can fill the
large triangle. Three different trees supply the three faces of a disc
with the same boundary.

\head{A question about explanations}
Benacerraf asked how an account of mathematical truth can fit an account
of mathematical knowledge \cite{ben}. Here the truth conditions and the
permitted questions have both been supplied in advance. Within that
limited setting we can isolate a precise issue. The interval in
\eqref{eq:inter} tells us which answers would suffice. It says nothing
about the cost of finding several of them together. When a new concept
makes one more question available, which of the old obstructions to joint
observation disappear?
\newpage

\linespread{1.02}\selectfont
\section*{Guide to the translations}
\pdfbookmark[1]{Guide and references}{guide}
{\small
\begin{tabular*}{\linewidth}{@{}p{.29\linewidth}@{\extracolsep{\fill}}p{.38\linewidth}p{.235\linewidth}@{}}
\toprule
\textsf{\textbf{Question}} & \textsf{\textbf{Geometric test}} & \textsf{\textbf{Data to keep}}\\
\midrule
Does $A$ entail $B$? & $A\in[\bot,B]$ & Origin and metric\\
Which $I$ can intervene? & $I\in[\tr,\neg\fa]$ & Shared variables\\
What does order change? & Area between the paths & Masses $u,t,f$\\
Does $b$ divide $n$? & The ray $1/b$ meets row $n$ & Unit of counting\\
Where is the error? & A marked walk has a shortcut & Both rank maps\\
Are the counts equal? & $\eta L=L$ & The two grid axes\\
What can be read together? & A simplex in $K_k$ & Allowed tests and $k$\\
\bottomrule
\end{tabular*}}

\head{Scope and provenance}
This paper develops a finite example of arithmetic expression geometry
\cite{yuan}. The L-shaped diagram used in Theorem~\ref{thm:matched}
is the special case $L(n,n,n-h,n-k)$ in the convention of
\cite[Theorem~1]{aguilo}. The six-direction graphs on Eisenstein quotients
studied in \cite{ej} provide related context. Our directed walks use just
two specified generators. The logical interpretation depends on keeping the
world labels through the two sorts.

Mingli Yuan proposed the research programme, the questions about
logical transport and divisibility, and the connection with Eisenstein
integers and Goldberg polyhedra. OpenAI Codex contributed mathematical
derivations, proofs, literature searches, figures, computation and
the English text. All proofs are independent of the computations.

\begingroup
\renewcommand{\refname}{References}
\fontsize{9.6}{11.55}\selectfont

\endgroup
\end{document}